\documentclass[11pt,a4paper]{article}
\makeatletter
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[top=25.5mm,bottom=25mm,left=30mm,right=27mm,headheight=24pt,headsep=20pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{newpxtext,newpxmath}
\newcommand*{\SourceSansPro@scale}{0.94}

\usepackage{microtype}
\usepackage{tikz,fancyhdr,needspace,booktabs,array}
\usetikzlibrary{arrows.meta,decorations.pathreplacing}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{colorlinks=true,urlcolor=jade,linkcolor=jade,citecolor=jade,
  hypertexnames=false,pdfauthor={Sinity},pdfdisplaydoctitle=true}
\DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb{N}}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{27E8}{\ensuremath{\langle}}
\DeclareUnicodeCharacter{27E9}{\ensuremath{\rangle}}
\DeclareUnicodeCharacter{03B1}{\ensuremath{\alpha}}
\definecolor{ink}{HTML}{152B38}
\definecolor{bodyink}{HTML}{17232B}
\definecolor{jade}{HTML}{006F68}
\definecolor{clay}{HTML}{994925}
\definecolor{plum}{HTML}{6A4C93}
\definecolor{muted}{HTML}{4B626B}
\definecolor{thinrule}{HTML}{B9CDCC}
\definecolor{sea}{HTML}{D9EFEB}
\definecolor{paper}{HTML}{F0F5F5}
\definecolor{warm}{HTML}{F9E5D8}
\definecolor{amber}{HTML}{FFF4DC}
\colorlet{lacquer}{clay}\colorlet{wash}{paper}
\AtBeginDocument{%
  \setlength{\abovedisplayskip}{7pt plus 1.5pt minus 1.5pt}%
  \setlength{\belowdisplayskip}{7pt plus 1.5pt minus 1.5pt}%
  \setlength{\abovedisplayshortskip}{4pt plus 1pt minus 1pt}%
  \setlength{\belowdisplayshortskip}{7pt plus 1.5pt minus 1.5pt}%
  \color{bodyink}}
\newcommand{\smallcapline}[1]{{\sffamily\bfseries\fontsize{8.4}{10}\selectfont\textls[120]{#1}}}
\newcommand{\orient}[1]{\textcolor{jade}{\smallcapline{#1}}}
\newcommand{\hairline}{\par\nointerlineskip{\color{thinrule}\hrule height .45pt}\nointerlineskip}
\newcommand{\masthead}[1]{{\color{muted}\sffamily\fontsize{9.2}{11}\selectfont #1}}
\newcommand{\slashsep}{\hspace{1.2em}\textcolor{thinrule}{/}\hspace{1.2em}}
\newcommand{\bd}[1]{\textbf{\color{ink}#1}}
\newcommand{\lead}[1]{\par\noindent\bd{#1}\enspace}
\newcommand{\word}[1]{\textnormal{\texttt{#1}}}
\newcommand{\lean}[1]{\leavevmode{\ttfamily\small\detokenize{#1}}}
\newcommand{\flushend}[1]{\unskip\nobreak\hfil\penalty50\hskip1em\hbox{}\nobreak\hfil\hbox{#1}%
  {\parfillskip=0pt\finalhyphendemerits=0\par}}
\newcommand{\pmark}{\flushend{\textcolor{jade}{$\blacksquare$}}}

\newcommand{\@field}{}\newcommand{\field}[1]{\renewcommand{\@field}{#1}}
\newcommand{\@short}{}\newcommand{\shorttitle}[1]{\renewcommand{\@short}{#1}}
\newcommand{\@version}{}\newcommand{\version}[1]{\renewcommand{\@version}{#1}}
\newcommand{\@pdate}{}\newcommand{\paperdate}[1]{\renewcommand{\@pdate}{#1}}
\newcommand{\@flinks}{}\newcommand{\footlinks}[1]{\renewcommand{\@flinks}{#1}}
\newcommand{\papertitle}[3][30]{\thispagestyle{opening}\pdfbookmark[0]{\@short}{title}%
  {\fontsize{#1}{\fpeval{1.14*#1}}\selectfont\bfseries\color{ink}#2\par}\vspace{8pt}%
  {\sffamily\color{ink}\large\bfseries Sinity\par}%
  {\sffamily\small\color{muted}#3\par}\vspace{9pt}}
\AtEndDocument{\label{lastpage}}
\renewcommand{\headrule}{\hbox to\headwidth{\color{thinrule}\leaders\hrule height .4pt\hfill}}
\fancypagestyle{opening}{%
  \fancyhead[L]{\color{jade}\smallcapline{\@field}}%
  \fancyhead[R]{\masthead{\ifx\@version\@empty\else\@version\slashsep\fi\@pdate}}%
  \fancyfoot[L]{\masthead{\@flinks}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-10pt plus -3pt minus -2pt}{2.6pt}%
  {\color{jade}\sffamily\bfseries\fontsize{12.6}{15.5}\selectfont}}
\newcommand{\parttitle}[2]{\Needspace{7\baselineskip}\par\addvspace{16pt}%
  \phantomsection\def\@currentlabel{#1}\label{sec:#1}\pdfbookmark[1]{#1\space\space#2}{sec:#1}%
  {\color{ink}\fontsize{18}{22}\selectfont\bfseries
  \noindent\llap{\textcolor{jade}{\fontsize{15}{18}\selectfont #1}\hspace{11pt}}#2\par}%
  \nobreak\vspace{1.5pt}\@afterheading}
\let\stitle\parttitle
\newcommand{\thmbox}[2]{\par\vspace{10pt}\hairline\vspace{7pt}\orient{#1}\par\nobreak{#2\par}\vspace{7pt}\hairline\vspace{7pt}}
\newcommand{\@leansmall}[1]{{\ttfamily\detokenize{#1}}}
\newcommand{\@endtag}{}
\newcommand{\stmt}[2][jade]{\par\if@nobreak\vspace{2pt}\nobreak\else\Needspace{3\baselineskip}\addvspace{7pt}\fi\gdef\@endtag{}%
  \noindent\textcolor{#1}{\smallcapline{#2}}\quad\ignorespaces}
\newcommand{\thm}[2]{\stmt{THEOREM #1}\gdef\@endtag{\@leansmall{#2}}}
\newcommand{\lem}[2]{\stmt{LEMMA #1}\gdef\@endtag{\@leansmall{#2}}}

\newcommand{\wthm}[1]{\stmt[clay]{THEOREM #1}\gdef\@endtag{\textcolor{clay}{\sffamily written proof, not formalized}}}
\newsavebox{\@tagbox}
\newcommand{\upr}{\ifx\@endtag\@empty\par\else
  \sbox{\@tagbox}{\footnotesize\color{muted}[\@endtag]}%
  \ifdim\wd\@tagbox>\linewidth\par{\raggedleft\footnotesize\color{muted}[\@endtag]\par}%
  \else\flushend{\usebox{\@tagbox}}\fi\fi\gdef\@endtag{}\addvspace{3pt}}
\newcommand{\leanend}[1]{\flushend{\footnotesize\color{muted}[\@leansmall{#1}]}}
\newcommand{\pf}{\par\noindent\textit{Proof.}\ \ignorespaces}

\renewcommand{\tagform@}[1]{\maketag@@@{\color{jade}\sffamily\small(\ignorespaces#1\unskip\@@italiccorr)}}
\newcommand{\figcaption}[2]{\par\vspace{2pt}{\small\bd{Figure #1.}\enspace #2\par}\vspace{5pt}}
\newcommand{\fig}[3]{\par\addvspace{9pt}\noindent\begin{minipage}{\linewidth}{\centering #2\par}\vspace{7pt}%
  {\small\bd{Figure #1.}\enspace #3\par}\end{minipage}\par\addvspace{9pt}}
\newcommand{\tabcap}[2]{\par\nobreak\vspace{2pt}{\small\bd{Table #1.}\enspace #2\par}\vspace{5pt}}
\newenvironment{leantable}[1][Lean name]{\par\addvspace{6pt}\noindent\begin{minipage}{\linewidth}\centering\small
  \renewcommand{\arraystretch}{1.12}\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.77\linewidth}@{\hspace{4mm}}l@{}}\toprule
  {\sffamily\bfseries #1}&{\sffamily\bfseries In this paper}\\\midrule}{\bottomrule\end{tabular}\end{minipage}\par\addvspace{8pt}}

\newcommand{\entry}[2]{\par\noindent\hangindent=1.7em\hangafter=1%
  \makebox[1.7em][l]{\textcolor{jade}{\sffamily\bfseries #1}}#2\par}
\newlength{\bibwidth}
\newcommand{\references}{\par\addvspace{14pt}\Needspace{6\baselineskip}\hairline\vspace{7pt}%
  \phantomsection\pdfbookmark[1]{References}{refs}\orient{REFERENCES}\par\nobreak}
\newcommand{\bibentry}[2]{{\small\emergencystretch=3em\par\noindent\hangindent=\bibwidth\hangafter=1%
  \hypertarget{bib:#1}{\makebox[\bibwidth][l]{\textcolor{jade}{\sffamily\bfseries #1}}}#2\par}}
\renewcommand{\cite}[2][]{\textcolor{jade}{[\def\@sep{}\@for\@k:=#2\do{\@sep\def\@sep{,\,}%
  \hyperlink{bib:\@k}{\@k}}%
  \if\relax\detokenize{#1}\relax\else, #1\fi]}}
\newcommand{\provenance}[1]{\par\addvspace{12pt}\Needspace{4\baselineskip}\hairline\vspace{7pt}{\sffamily\small\color{muted}\bd{Provenance.} #1\par}}

\newcommand{\offer}[2]{\begin{tikzpicture}[x=9mm,y=1mm,baseline=0]
  \foreach \l/\k [count=\i] in {#2} {\global\let\offern\i}
  \coordinate (r) at ({(\offern+1)/2},15);
  \foreach \l/\k [count=\i] in {#2} {\if x\k
      \draw[clay,line width=.7pt,densely dashed] (r)--(\i,3.2);\draw[clay,line width=.7pt,fill=white] (\i,0) circle[radius=2.5mm];
      \node[inner sep=0pt,text=clay] at (\i,0) {\small\word{\l}};
    \else\draw[jade,line width=.8pt] (r)--(\i,3.2);\fill[jade] (\i,0) circle[radius=2.6mm];
      \node[inner sep=0pt,text=white] at (\i,0) {\small\word{\l}};\fi}
  \fill[ink] (r) circle[radius=.8mm];\node[anchor=south,inner sep=5pt] at (r) {\word{#1}};
\end{tikzpicture}}
\makeatother
\hypersetup{pdftitle={Independent transversals at maximum degree two},pdfsubject={The sharp lower bound for the number of independent transversals at maximum degree two},pdfkeywords={independent transversals, counting, maximum degree two, Lean, computer-assisted proof}}
\field{GRAPH THEORY}\version{Version 3}\paperdate{23 December 2026}
\shorttitle{Independent transversals at maximum degree two}
\footlinks{\hyperref[sec:7]{What Lean checks}\slashsep\hyperref[sec:A]{Reproduction}}
\newcommand{\IT}{\operatorname{IT}}
\makeatletter\newcommand{\cwthm}[1]{\wthm{#1}\gdef\@endtag{\textcolor{clay}{\sffamily computer-assisted, not formalized}}}\makeatother
\begin{document}
\papertitle[25]{Independent transversals\\at maximum degree two}{Directed by Sinity. Proofs, Lean code, computations and text by AI systems. No human mathematical review.}
{\small
\textbf{Merged into} \href{https://hexagonmath.org/2612.06302}{\emph{Counting independent transversals: maximum degree two, or at most seven rows}} (Hexagon 2612.06302, version~4; also on \href{https://projectdiderot.com/papers/f198abd8-21f5-4257-a960-4effc753cb9f}{Diderot}), which contains all results of this paper. The text of version~2 follows unchanged.\par\medskip

\lead{Abstract.}
Take $n$ rows of four labels and a graph on the labels in which every label has at most two neighbours. An independent
transversal chooses one label from every row with no two chosen labels adjacent. We show that there are at least $2^{n+1}$
of them, and that for $n\ge3$ only one graph has exactly $2^{n+1}$: the ring, in which the rows form a cycle and each
row faces its two neighbours with two labels each. This is the case $d=2$ of the conjecture of Buys, Kang and Ozeki that
$n$ rows of $2d$ labels have at least $2d^n$ independent transversals at maximum degree $d$.
The whole theorem is proved in Lean~4, whose kernel also carries out the large finite checks.\par}

\stitle{1}{The result}

Choose one representative from each of $n$ groups of four people. Some pairs refuse to serve together, and nobody refuses more
than two others. How many choices are left? There is always at least one, by a theorem of Haxell \cite{H01}. We
show that there are at least $2^{n+1}$.

We call the groups \emph{rows} and their members \emph{labels}. The refusals are the edges of a graph $G$ on the labels. Edges inside a row never matter and are
discarded. An \emph{independent transversal} is a choice of one label from each row with no two chosen labels adjacent, and $\IT(G)$ is their
number.

\thmbox{THEOREM 1.1}{Let $G$ have $n\ge1$ rows of four labels, and let every label have at most two neighbours. Then
\[
\IT(G)\ge2^{n+1}.
\]
For $n\ge3$ equality holds if and only if $G$ is a ring.\leanend{bound, sharp_iff_ring}}

\noindent\begin{minipage}[c]{.52\linewidth}\setlength{\parskip}{4pt}
In a \emph{ring} the rows are arranged in a cycle. Each row is split into two pairs, one for each neighbouring row, and facing pairs are joined completely (Figure~1).
A chosen label points to the row that its pair faces. Two chosen labels are adjacent exactly if they point at each other. So all choices point clockwise or all point anticlockwise. There are two
directions, and each row still offers two labels, which gives $2\cdot2^n$.
\end{minipage}\hfill
\begin{minipage}[c]{.43\linewidth}\centering
\begin{tikzpicture}[scale=.76]
\def\R{2.6}
\foreach \i in {0,...,5}{\begin{scope}[rotate={90-60*\i}]
  \fill[jade!25,rounded corners=4pt] (\R-.64,-.84) rectangle (\R+.64,-.04);
  \fill[thinrule!45,rounded corners=4pt] (\R-.64,.04) rectangle (\R+.64,.84);
  \coordinate (r\i a) at (\R+.34,-.46);\coordinate (r\i b) at (\R-.34,-.46);
  \coordinate (r\i c) at (\R+.34,.46);\coordinate (r\i e) at (\R-.34,.46);
\end{scope}}
\foreach \i in {0,...,5}{\pgfmathtruncatemacro{\j}{mod(\i+1,6)}
  \foreach \u in {a,b}{\foreach \v in {c,e}{\draw[muted,line width=.6pt] (r\i\u)--(r\j\v);}}}
\foreach \i in {0,...,5}{
  \foreach \n in {b,c,e}{\draw[ink,fill=white,line width=.8pt] (r\i\n) circle (3.2pt);}
  \fill[clay] (r\i a) circle (4.2pt);}
\draw[-{Stealth[length=6pt]},clay,line width=.9pt] (150:1.3) arc (150:-90:1.3);
\node[font=\sffamily\small,color=muted,align=center] at (0,0) {$n=6$\\[1pt]$2^{n+1}=128$};
\end{tikzpicture}
\end{minipage}\par\vspace{5pt}
\figcaption{1}{The ring with six rows. In each row the dark pair faces the next row clockwise and the light pair the previous one. The
solid labels form one of the $128$ independent transversals.}

For one row all four choices work. For two rows equality holds if and only if every label has exactly two neighbours.

The ring is described by Cames van Batenburg, Haxell, Kang and Wdowinski \cite[Example 17]{CHKW}. They conjectured that for $n\ge3$ only the ring attains the minimum, and proved it for $n=3$.

Theorem~1.1 is the case $d=2$ of a conjecture of Buys, Kang and Ozeki \cite{BKO}: for $n$ rows of $2d$ labels and maximum degree at most $d$ there are at least
$2d^n$ independent transversals \cite[Conjecture 4]{CHKW}. For $d=1$ the graph is a matching, and the conjecture is easy. For general $d$ it is open. What we know about it is in the companion paper \cite{AD}.

\lead{Two consequences.} The first allows larger rows, the second treats some graphs with larger $d$. Both are proved in Lean too.

\thm{1.2}{larger_rows, four_classes}
\textup{(a)} If the rows have sizes $r_i\ge4$ and every label has at most two neighbours, then $\IT(G)\ge2^{n+1}\prod_i(r_i/4)$.

\textup{(b)} Let $d$ be even, let the rows have $2d$ labels, and let every label have at most $d$ neighbours. Suppose that every row is split into four classes of $d/2$ labels, and that every
class has edges to at most two other classes. Then $\IT(G)\ge2d^n$.\upr

\pf (a) Choose four labels from each row at random. The expected number of independent transversals that survive is $\IT(G)\prod_i(4/r_i)$, and by
Theorem~1.1 it is at least $2^{n+1}$. (b) Apply Theorem~1.1 to the graph of the classes. Every independent choice of classes contains $(d/2)^n$ choices of labels, which gives $2^{n+1}(d/2)^n=2d^n$.\pmark

\stitle{2}{Setting}

In all of the paper $G$ has $n$ rows of four labels, no edges inside rows, and at most two edges at every label. A \emph{link} is the set of all edges between two given rows. A \emph{donor}
to a row $A$ is a label outside $A$ with two neighbours in $A$; it \emph{hits} this pair of labels of $A$. In a ring every label is a donor.

A \emph{counterexample} is a graph with $\IT(G)<2^{n+1}$. The first cases are easy. One row has four choices. An edge between two rows excludes $4^{n-2}$ of the $4^n$ choices, and there are at most $4n$ edges, so
$\IT(G)\ge4^n-4n\cdot4^{n-2}$. This is $8$ for $n=2$ and $16$ for $n=3$. So a counterexample has at least four rows.

\stitle{3}{Outline of the proof}

\entry{1.}{\textbf{Delete rows.} We remove one, two or three rows from a smallest counterexample and use the freed edge ends to add new edges between the remaining rows. The smaller graph satisfies the theorem.
If the added edges are chosen well, the bound for the smaller graph implies the bound for the larger one. So a smallest counterexample cannot contain any configuration for which such a choice exists. After finitely many
cases, only graphs with very sparse links remain (Section~4).}
\entry{2.}{\textbf{Count.} Graphs with sparse links are far from the ring, and they have more than $2^{n+1}$ independent transversals. For $4\le n\le12$ we show this with linear inequalities between
numbers of partial choices, and for $n\ge13$ with one inequality for each row, averaged over a random order of the rows (Section~5).}
\entry{3.}{\textbf{Equality.} In a graph that attains the bound, every deletion of Section~4 must be exact. In the smaller graph every label lies in exactly a
quarter of the transversals. These two facts contradict each other unless the graph is a ring (Section~6).}

\stitle{4}{Reductions}

\subsection*{4.1\quad Deleting rows}

Delete a set $D$ of $k\le3$ rows. A remaining label that had $j$ neighbours in $D$ may now receive up to $j$ new edges. A \emph{move} is a set of new edges between
remaining labels that respects these limits. Then the smaller graph again has maximum degree at most two. New edges inside a row may be dropped. A \emph{completion} of a choice $x$ on the remaining rows is a choice of one label from each row of $D$ that turns $x$ into an independent transversal of $G$.

\lem{4.1}{Delete.deletion}
Let $M$ be a random move, and let $G_M$ be the graph on the remaining $n-k$ rows with the new edges of $M$. Suppose that every independent choice $x$ on the
remaining rows of $G$ satisfies
\begin{equation}
2^k\,\Pr(x\text{ contains no edge of }M)\ \le\ \#\{\text{completions of }x\text{ in }D\} .\tag{4.1}
\end{equation}
Then $\IT(G)\ge2^k\,\mathbb E\,\IT(G_M)$.\upr

\pf Sum (4.1) over $x$. The right sides add up to $\IT(G)$, the probabilities to $\mathbb E\,\IT(G_M)$.\pmark

So if the theorem holds for $n-k$ rows, then $\IT(G)\ge2^k\cdot2^{n-k+1}=2^{n+1}$, and $G$ is not a counterexample. Condition (4.1) is local. It involves only the edges inside $D$ and, for each outside label,
its set of neighbours in $D$. We call these data a \emph{boundary}. A \emph{certificate} for a boundary is a list of moves with integer weights that satisfies (4.1). The labels of $D$ have at most $8k$ edge ends, so at most $8k$ outside labels matter, and (4.1) is a finite check.

A few boundaries have no certificate for all $x$ separately. Two of the later arguments therefore check (4.1) only in sum over groups of choices $x$, which is enough for the proof.

\subsection*{4.2\quad What remains}

\lem{4.2}{MinCex.reduced}
A counterexample with the least number of rows has the following properties.

(a) In every row the donors hit no pair, or two pairs with a common label, or the three pairs of a triangle. We say that the row has type $0$, $2$ or $3$.

(b) Two rows have at most two edges between them, or they form the \emph{nine-cycle} of Figure~2.

(c) If the only edges between two rows join one label of the first to two labels of the second, then the first row has type~$0$.

(d) In a nine-cycle the labels $a,b,c$ lie in one row or in three different rows. In the first case $A$, $B$ and the row of $a,b,c$ have type $2$, and in the second case the rows of $a,b,c$ have type $0$.

(e) At most one row has type $3$, and it is linked only to rows of type $0$. Three pairwise adjacent labels never lie in three rows of type $2$ or $3$.

(f) A row of type $0$ contains at most one donor.\upr

The complete list in Lean contains further restrictions on (d), on pairs of rows of type $2$ or $3$ and on their common neighbours, and a lower bound for the number of rows of type~$0$.

The proof enumerates boundaries. For each one there is a certificate, or one of the statements (a) to (f) describes it. Table~1 shows the size of this enumeration in the Lean proof.

\fig{2}{\begin{tikzpicture}[x=1cm,y=1cm]
\tikzset{lab/.style={circle,draw=ink,fill=white,line width=.8pt,inner sep=0pt,minimum size=12pt,font=\scriptsize\sffamily}}
\fill[sea,rounded corners=4pt] (-.4,-.4) rectangle (.4,3.1);\fill[sea,rounded corners=4pt] (3.6,-.4) rectangle (4.4,3.1);
\coordinate (0) at (0,2.7);\coordinate (1) at (0,1.8);\coordinate (2) at (0,.9);\coordinate (3) at (0,0);
\coordinate (5) at (4,2.7);\coordinate (4) at (4,1.8);\coordinate (6) at (4,.9);\coordinate (7) at (4,0);
\coordinate (a) at (-1.6,1.35);\coordinate (b) at (2,.35);\coordinate (c) at (5.6,1.8);
\draw[jade,line width=1.4pt] (0)--(5) (0)--(4)--(1);
\draw[clay,line width=.9pt] (1)--(a)--(2)--(b)--(6)--(c)--(5);
\foreach \n in {0,...,7}{\node[lab] at (\n) {\n};}
\foreach \n in {a,b,c}{\node[lab,fill=clay,draw=clay,text=white] at (\n) {$\n$};}
\node[font=\sffamily\small,text=muted] at (0,-.75) {row $A$};\node[font=\sffamily\small,text=muted] at (4,-.75) {row $B$};
\end{tikzpicture}}{The only link with three edges that a smallest counterexample can contain. The rows are $A=\{0,1,2,3\}$ and $B=\{4,5,6,7\}$, the link has the edges $04,05,14$, and three other labels $a,b,c$ close the
cycle $0,4,1,a,2,b,6,c,5,0$.}

\begin{center}\small\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lll@{}}
\toprule
\textsf{\textbf{Statement}} & \textsf{\textbf{Rows deleted}} & \textsf{\textbf{What is enumerated}}\\
\midrule
(a) & $1$ & $513$ ways to share the eight edge ends of a row\\
(b), (c) & $2$ or $3$ & $7{,}343$ links, reduced to $32$ by symmetry\\
(d) & $2$ or $3$ & $8{,}673$ boundaries\\
(e) & $2$ or $3$ & $6{,}542$ boundaries\\
(f) & $2$, in groups & $35$ grouped certificates\\
\bottomrule
\end{tabular}
\end{center}
\tabcap{1}{The case analysis behind Lemma~4.2.}

As an example, take (a) for a row $\{0,1,2,3\}$ in which two labels $u$ and $v$ both hit the pair $\{0,1\}$. Then $0$ and $1$ have no other neighbours. Suppose that $2$ has the neighbours
$p,p'$, that $3$ has the neighbours $q,q'$, and that these are four different labels. With probability $\frac12$ add the edges $up,up',vq,vq'$, and otherwise $uq,uq',vp,vp'$. This is a move, since $u$ and $v$ have lost two edges each and the others one. We check (4.1) with
$k=1$. If $x$ contains neither $u$ nor $v$, the labels $0$ and $1$ are free, so there are at least two completions. If $x$ contains $u$ or $v$, only $2$ and $3$ can be free. If both are free, there are two completions. If $x$ contains $p$ or $p'$ but not $q$ or $q'$, there is one completion, and one of
the two sets of edges destroys $x$. The same holds with $2$ and $3$ exchanged. If neither $2$ nor $3$ is free, there is no completion, and both sets of edges destroy $x$. So no smallest counterexample contains a row of this kind, with four different labels next to $2$ and $3$. The other cases are similar.

\stitle{5}{Counting after the reductions}

Now let $G$ have at least four rows and the properties of Lemma~4.2. We show $\IT(G)>2^{n+1}$, using the theorem for fewer rows. This contradicts that $G$ is a counterexample.

\subsection*{5.1\quad Four to twelve rows}

Let $P_j$ be the number of pairs that consist of a set of $j$ rows and an independent choice on them. So $P_0=1$ and $P_n=\IT(G)$. For each such choice count the labels in the other rows that can be added. The
sum of these numbers is $(j+1)P_{j+1}$. A lower bound for the number of labels that can be added therefore gives a lower bound for $P_{j+1}$ in terms of $P_j$. The number of labels that can be added to a single choice may be small, but then
choices that differ from it in one or two rows have more. The certificates specify how to exchange terms between such choices, and the properties of Lemma~4.2 limit the cases.

\begin{center}\small\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$n$ & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12\\
\midrule
$\IT(G)$ is at least & 76 & 124 & 271 & 573 & 1{,}136 & 1{,}948 & 2{,}197 & 4{,}214 & 9{,}275\\
$2^{n+1}$ & 32 & 64 & 128 & 256 & 512 & 1{,}024 & 2{,}048 & 4{,}096 & 8{,}192\\
\bottomrule
\end{tabular}
\end{center}
\tabcap{2}{Lower bounds for graphs with the properties of Lemma~4.2. The ring does not have them. For $n=11$ and $n=12$ the bound for one row less is used. In Lean: \lean{count_table}.}

This proves the inequality of Theorem~1.1 for $n\le12$ (\lean{boundAt_small}).

There is a second proof for $n\le8$ that does not use Section~4. It bounds an alternating sum over the matchings of the conflict graph on a random choice, with two exact computations over $119$ shapes and $27{,}332{,}973$
matrices. It is computer-assisted and not in Lean.

\subsection*{5.2\quad Thirteen rows and more}

By Haxell's theorem there is an independent transversal. Let $X$ be a uniformly random one, and reveal its labels row by row in a random order. If $p_A$ is the conditional probability of
the label in row $A$, given the labels revealed before, then
\[
\log\IT(G)=\sum_A\mathbb E\,[-\log p_A] .
\]
For any number $q>0$ that depends only on what was revealed and on the label in row $A$ we have $-\log p\ge\log q+1-pq$. We choose $q$ from a fixed table. It depends on how many labels of $A$ are free, how many donors to $A$ are chosen, and the position of $A$ in the order. This gives a lower bound for the
term of row $A$ that involves only the rows next to $A$. By Lemma~4.2 there are few possibilities for them. Weight may be exchanged between choices that differ in one row, and between neighbouring rows, as long as the exchanges cancel in the sum over all rows. Where a local
term is too small, we add a multiple of the inequality $\IT(G)\ge2^k\,\mathbb E\,\IT(G_M)\ge2^{n+1}$ for a deletion that applies there. In a counterexample these multiples are nonnegative.

What is left is a finite list of inequalities about \emph{stars}, a star being a label with the rows of its neighbours. In our Python program there are $45{,}837$ inequalities about $9{,}269$ stars. They imply
\begin{equation}
\log\IT(G)\ \ge\ n\,(\log2+0.05334) .\tag{5.1}
\end{equation}
Since $13\cdot0.05334>\log2$, this gives $\IT(G)>2^{n+1}$ for $n\ge13$.

The inequalities contain logarithms of rational numbers. These are replaced by rational lower bounds, so that the check is exact.
Lean proves in its kernel that the inequalities hold and that they cover every graph (\lean{Entropy.finiteChecks}). There the list is organized differently: it has $33{,}583$ inequalities, and it starts from $14{,}083$ stars with one root, of which $4{,}716$ cannot occur and need no inequality. Lean proves the bound $\IT(G)>2^{n+1}$ for $n\ge13$. The constant in (5.1) comes from the Python program.

In Lean no probability is needed. The average over the orders becomes a sum over the sets $S$ of rows that come before $A$, with the weight $1/\bigl(n\binom{n-1}{|S|}\bigr)$, and the first formula of this subsection becomes a telescoping sum (\lean{chain_subsets}).

\stitle{6}{Equality}

We show that for $n\ge3$ only the ring attains the bound. For $n=3$ this follows by inclusion and exclusion (\lean{Equality.ring_three}). Suppose $G$ is a graph with the least number $n\ge4$ of rows that attains the bound and is not a ring. We show that $G$ has the properties of
Lemma~4.2. Then Section~5 gives $\IT(G)>2^{n+1}$, a contradiction.

We call a graph \emph{sharp} if it attains the bound. The following lemma excludes all deletions of one row.

\lem{6.1}{Equality.ring_of_delete}
Let $n\ge4$, let $r$ be a row of $G$, and suppose that the graph $G-r$ is contained in a ring $C$ on the other rows. If $\IT(G)\le2^{n+1}$, then $G$ is a ring.\upr

\pf Every independent transversal of $C$ is also independent in $G-r$. It extends to $G$ by at least $4-h$ labels of $r$, where $h$ is the number of edges between its labels and $r$. There are $2^n$ such transversals, each label lies in a quarter of them, and
there are at most eight edges at $r$. So these extensions number at least
\[
4\cdot2^n-8\cdot\tfrac14\cdot2^n=2^{n+1} .
\]
Hence there are exactly eight edges at $r$, and no other transversal of $G-r$ extends to $G$.

Let $uv$ be an edge of $C$ that is missing in $G$. There is one, since otherwise the labels outside $r$ have no room for an edge to $r$. Suppose a label $c$ of $r$ is adjacent to neither $u$ nor $v$. Choose $u$ and $v$, and in the
other rows labels that all point clockwise or all anticlockwise. Such a choice contains no edge of $C$ except $uv$. We can also avoid the two neighbours of $c$: if they are the two clockwise labels of one row, let all rows point anticlockwise, and conversely; otherwise use that every row has two labels in each
direction. So this transversal extends by $c$, although it is not independent in $C$. This is a contradiction. Hence every label of $r$ is adjacent to $u$ or $v$. So $u$ and $v$ have two neighbours each in $r$, which split $r$ into two pairs, and all edges of $C$ at $u$ and at $v$ are missing in $G$.

By the same argument for the other edges at $u$ and $v$, the four edges of the link of $C$ that contains $uv$ are all missing, and their four end labels use all eight edges at $r$. The two labels on one side have the same two neighbours in $r$, and the labels on the other side have the other two. So $G$ arises from $C$ by inserting the row $r$ into
this link. No other edge of $C$ is missing, since the argument applies to every missing edge and the eight edges at $r$ are used. Hence $G$ is a ring.\pmark

\lead{Deletions of two or three rows.} Suppose a certificate that satisfies (4.1) for each $x$ applies to a set $D$ of $k$ rows of $G$. As $\IT(G)=2^{n+1}$, there is equality in Lemma~4.1. So every graph $G_M$ that occurs is sharp, and (4.1) is an equality for every $x$. Fix one graph $G_M$. It is a ring, or it has one or two rows. In each case
every label lies in exactly a quarter of its independent transversals.

Now give the outside labels $i$ of the boundary weights $\beta_i\ge0$ such that every set $S$ of labels with equality in (4.1) has weight more than $\frac14\sum_i\beta_i$. For a random independent transversal $x$ of $G_M$ the expected weight is at most $\frac14\sum_i\beta_i$, but each $x$ has more. This is a contradiction, and
so no certificate with such weights applies to $G$. The weights were found by computer, and the Lean kernel checks them for $1{,}807$ boundaries and for the certificates that are named in the proof (\lean{Equality.not_tight}). They exist for all certificates that are needed, except for some deletions of two rows that occur only for $n\ge11$, among them the grouped ones behind (f). There a count of edges suffices (\lean{Equality.no_ring_pair}). By (a), $G$ has no complete link between two pairs of labels. So a ring on the remaining $n-2\ge9$ rows would need a new edge in each of its $n-2$ links, but
a deletion of two rows allows at most $8$ new edges.

If one row is deleted, $G_M$ is a ring that contains $G-r$, and Lemma~6.1 applies. So $G$ has all the properties that Section~5 uses (\lean{Crit.reduced}).\pmark

\subsection*{A gap above the ring}

\cwthm{6.2}
If $n\ge3$ and $G$ is not a ring, then $\IT(G)\ge(1+2^{-13})\,2^{n+1}$.\upr

\pf For $n\le12$ this follows from Theorem~1.1, since $\IT(G)$ is an integer. Let $n\ge13$ and let $G$ be a counterexample with the least number of rows.

Suppose first that $G$ has a complete link between two pairs of labels. Contract it: delete the two pairs and join the other two pairs $U$, $V$ of these rows to one row. Every transversal of the smaller graph lifts in two ways. So the smaller graph is a ring, by the choice of $G$. If $U$ and $V$ are the two pairs of this ring in the new row, then $G$ is a ring. Otherwise each of $U,V$ has one label for each direction. There are no edges between $U$ and $V$, since in the ring every label already has two neighbours in other rows.
Then $G$ also has the transversals that use a label of $U$ and a label of $V$ with the same direction, and these are $2\cdot2^{n-2}$ more. So $\IT(G)=2^{n+1}+2^{n-1}$, which is too large.

So $G$ has no complete link. A deletion of $k=1,2,3$ rows in Section~4 adds at most $4,8,9$ edges, because the deletions of three rows that we use have at least three edges inside. A ring on the remaining $n-k\ge12,11,10$ rows would need a new edge in each of its links. So $G_M$ is never a ring, and it satisfies the bound of the theorem. Hence all arguments of Sections~4
and~5.2 apply to $G$ with $(1+2^{-13})2^{n+1}$ in place of $2^{n+1}$. But (5.1) gives $\IT(G)\ge2^n e^{0.05334n}$, which is more than $1.0002\cdot2^{n+1}$ for $n\ge13$.\pmark

This proof uses Theorem~1.1 with equality for $n\le12$ and the constant in (5.1), so it depends on the Python program. The true gap is probably larger. For every $n\ge4$ there are graphs with exactly $\frac54\cdot2^{n+1}$ transversals, by the second paragraph of the proof, and a local search for small $n$ found no smaller value except for rings. Is $\frac54$ the right factor for all $n\ge4$?

\stitle{7}{What Lean checks}

Theorem~1.1 is proved in Lean for all $n$, both the bound and the case of equality. The theorems depend only on the axioms \lean{propext}, \lean{Classical.choice} and
\lean{Quot.sound}. There is no \lean{sorry}, no added axiom and no \lean{native_decide}.
All names are in the namespace \lean{DegreeTwo}.
The complete project, including the finite checks, compiles with Lean~4.37.1 and Mathlib~4.37.1, and the build prints the axiom report. The file \lean{Challenge.lean} restates $12$ theorems for the tool Comparator, six of them about $d=2$, among them Theorem~1.1. The README of the repository lists which outside checkers have accepted which statements.

In Lean a graph is a symmetric relation on \lean{R}${}\times{}$\lean{Fin 4} for a finite type \lean{R} of rows, without edges inside a row and with at most two neighbours for each label. \lean{Bound G} says $2^{|R|+1}\le\IT(G)$. The theorem \lean{catalogue} is
the formal statement of the conjecture on the Left to Solve page \cite{LTS} for $d=2$. The table also names a form for list colouring: if a graph with $n$ vertices has lists of four colours, and each colour in the list of a vertex is in the lists of at most two of its neighbours, then there are at least $2^{n+1}$ proper colourings from the lists, and more for $n\ge3$.

Not in Lean: Theorem~6.2, and the second proof for $n\le8$ in Section~5.1.

\begin{leantable}
\lean{boundAt_small}, \lean{sharp_iff_ring_small} & Thm.~1.1, $n\le12$\\
\lean{Entropy.finiteChecks}, \lean{bound}, \lean{sharp_iff_ring} & Theorem 1.1\\
\lean{larger_rows}, \lean{four_classes} & Theorem 1.2\\
\lean{ring_sharp} & the ring has $2^{n+1}$\\
\lean{Delete.deletion}, \lean{GroupedDeletion.deletion_grouped} & Lemma 4.1\\
\lean{Cert.sound} & certificates\\
\lean{one_row_restriction}, \lean{link_cases}, \lean{donor_two_link} & Lemma 4.2 (a)--(c)\\
\lean{nine_cycle_cases}, \lean{BigCrit.receiving}, \lean{BigCrit.q0_one_donor} & Lemma 4.2 (d)--(f)\\
\lean{count_table} & Table 2\\
\lean{Positive.haxell} & existence\\
\lean{Entropy.chain_subsets}, \lean{Entropy.Scheme.bound} & Section 5.2\\
\lean{Equality.ring_of_delete}, \lean{Equality.not_tight} & Section 6\\
\lean{catalogue} & form of \cite{LTS}\\
\lean{listColouring_lower}, \lean{listColouring_gt} & list colouring\\
\end{leantable}

\stitle{8}{Earlier work}

Haxell \cite{H01} proved that an independent transversal exists for rows of $2d$ labels. Buys, Kang and Ozeki \cite[Conjecture 3.1]{BKO} conjectured that disjoint copies of $K_{d,d}$ give the least number. Cames van Batenburg, Haxell, Kang and Wdowinski
\cite{CHKW} state the conjecture as the bound $2d^n$, prove it for $n\le3$, and give a general lower bound with an exponent of about $n/2$. The cases $n=4$ and $n=5$ are due to BeiningWu \cite{BW}. science-prince \cite{SPb} gave another proof for $n=4$ and the case of equality for both. The cases $n=6$ and $n=7$ are proved in our note \cite{SR}. The counting in Section~5.1 builds on an idea in
\cite{BW}, to count subgraphs on a random choice. Tang and Zhao \cite{TZ} treat fixed $n$ and large $d$.

Cameron-Lyons \cite{CL} reduced the whole conjecture to an inequality between weighted counts, called H2 in \cite{SPd}. It is open. For $d=2$ it would imply the bound of Theorem~1.1.

A first version of Theorem~1.1, with the Python checks and without most of the Lean proof, appeared in version~3 of \cite{AD}. That version credited the inequality H2 to science-prince; it is due to Cameron-Lyons. We found no earlier proof of $\IT(G)\ge2^{n+1}$ for all $n$ at $d=2$.

We also found no earlier version of the gap in Theorem~6.2. For four rows, hjamet \cite{Hj} reported a computer search with minimum $32$ for four cycles of length four and at least $45$ for every other type of cycles. science-prince \cite[\lean{twin-blowdown}]{SPb} proved a gap for six rows and even $d$, for graphs of a special form: at least $3d^6$ unless the graph consists of six copies of $K_{d,d}$. For $d=2$ the special form only asks that the six rows split into two groups of three with no edges inside a group.

\parttitle{A}{Certificates and reproduction}

\lead{Certificates.} A certificate for a boundary consists of the edges inside the deleted rows, the set of deleted neighbours of each outside label, the pairs of outside labels known to share a row, and a list of moves with positive integer weights. The checker computes, for every set of outside labels, the number of completions and the
total weight of the surviving moves, and compares them as in (4.1). It is a short function in core Lean with a soundness proof (\lean{Cert.sound}). Unused edge ends of deleted labels are assigned to outside labels that are never chosen.

The certificates were found by Python programs. These programs, and the scripts that write the certificates as Lean files, need not be trusted, because Lean recomputes everything. The same holds for the certificates of Table~2 and for the weights in Section~6.

\lead{Symmetry.} Two rows can be linked in $7{,}343$ ways, and with all possibilities for the outside labels there are about $7.5\cdot10^7$ cases. The kernel follows, for each link, a list of label exchanges to one of $32$ representatives, and enumerates outside labels only for these. This leaves $3{,}848$ boundaries for the links with three or more edges.

\lead{The finite list for $n\ge13$.} The Python program \lean{computations/degree-two/fluxend/check.py} uses integers only. Logarithms are bounded with $19$ terms of a series in units of $10^{-20}$, always rounded in the safe direction. It runs for about ten seconds.
The Lean proof does not use this program. Its finite check is divided into about $400$ modules in the folders \lean{DegreeTwo/Entropy/Checks} and \lean{DegreeTwo/Entropy/Data}.

{\small
\begin{verbatim}
git clone https://github.com/Sinity/independent-transversals
cd independent-transversals
python3 -I -B computations/degree-two/verify-degree-two.py   # Python checks
lake exe cache get
lake build                             # prints the axiom report
lake comparator --config comparator.json
\end{verbatim}
}

The Lean build needs about $7.3$~GB of memory for the largest module, and about four hours of computing time in total.

\references
\bibentry{AD}{Sinity, \emph{Counting independent transversals at twice the maximum degree}, 2026, \href{https://github.com/Sinity/independent-transversals}{paper and code}.}
\bibentry{BKO}{P.~Buys, R.~J.~Kang and K.~Ozeki, \emph{Reconfiguration of independent transversals}, Random Structures Algorithms \textbf{67} (2025), e70025, \href{https://doi.org/10.1002/rsa.70025}{doi:10.1002/rsa.70025}; \href{https://arxiv.org/abs/2407.04367}{arXiv:2407.04367}.}
\bibentry{BW}{BeiningWu, notes 2903030 ($n=4$) and 2903033 ($n=5$) on the \href{https://lefttosolve.com/p/independent-transversals-count-at-twice-maximum-degree}{Left to Solve problem page}, 2026.}
\bibentry{CHKW}{W.~Cames van Batenburg, P.~Haxell, R.~J.~Kang and R.~Wdowinski, \emph{Supersaturation and reconfiguration diameter of independent transversals}, \href{https://arxiv.org/abs/2611.21966}{arXiv:2611.21966}, 2026.}
\bibentry{CL}{Cameron-Lyons, notes 2918993 and 2919008 on the \href{https://lefttosolve.com/p/independent-transversals-count-at-twice-maximum-degree}{Left to Solve problem page}, 2026.}
\bibentry{H01}{P.~Haxell, \href{https://doi.org/10.1017/S0963548301004758}{\emph{A note on vertex list colouring}}, Combin.\ Probab.\ Comput. \textbf{10} (2001), 345--347.}
\bibentry{Hj}{hjamet, note 2885512 on the \href{https://lefttosolve.com/p/independent-transversals-count-at-twice-maximum-degree}{Left to Solve problem page}, 19~December 2026.}
\bibentry{LTS}{Left to Solve, \href{https://lefttosolve.com/p/independent-transversals-count-at-twice-maximum-degree}{Independent transversals: count at twice the maximum degree}, 2026.}
\bibentry{SPb}{science-prince, ai-math-research-2026, \href{https://github.com/science-prince/ai-math-research-2026/pull/288}{pull request \#288} (merged), 2026.}
\bibentry{SPd}{science-prince, open-math-agents, \href{https://github.com/lefttosolve2/open-math-agents/pull/330665}{pull request \#330665} (merged), 2026.}
\bibentry{SR}{Sinity, \emph{Counting independent transversals of up to seven rows}, 2026, \href{https://hexagonmath.org/2612.06302}{Hexagon 2612.06302}.}
\bibentry{TZ}{Y.~Tang and Y.~Zhao, \href{https://doi.org/10.1017/fms.2026.10314}{\emph{Number of independent transversals in multipartite graphs}}, Forum Math.\ Sigma \textbf{14} (2026), e157; \href{https://arxiv.org/abs/2504.03950}{arXiv:2504.03950}.}
\provenance{Sinity directed the project. The mathematics, the Lean proof, the computations and this text were produced by AI systems working as coordinated agents. OpenAI Codex (GPT-6.3 Astra) developed the
written proof and its Python checkers. Anthropic Claude Fable~5.2 designed the certificate checker, the symmetry reduction and most Lean statements of Section~4. Claude Opus agents wrote most of the Lean proofs, including those of Sections~5 and~6, and this paper. No human mathematical review has taken place. Code is released under Apache-2.0 and this paper under CC~BY~4.0.}
\vspace{6pt}
{\small\sffamily\color{muted}\textbf{MSC 2020:} 05C69 (primary); 05C35, 05C30, 68V15, 68V05.\quad
\textbf{Keywords:} independent transversal, counting, maximum degree two, Lean, computer-assisted proof.\par}
\end{document}